\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=164mm,top=23mm,bottom=23mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}

\usepackage{enumitem,xcolor,fancyhdr,etoolbox}
\makeatletter
\patchcmd{\l@section}{1.0em}{.33em}{}{\PackageError{paper}{Check section spacing}{}}
\makeatother
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftex}{239C}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightex}{239F}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdftitle={Prescribing harmonic measure on Cantor sets},pdfsubject={Exact Hausdorff densities on the line and in the plane}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\setlist{topsep=5pt,itemsep=3pt,parsep=0pt}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=2.2em}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\hypersetup{bookmarksdepth=2}
\newcommand{\cH}{\mathcal H}
\newcommand{\cP}{\mathcal P}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}

\newcommand{\diam}{\operatorname{diam}}

\newcommand{\dd}{\,d}
\newcommand{\rc}{\operatorname{Re}}
\newcommand{\Log}{\operatorname{Log}}

\newcommand{\wt}{\widetilde}
\newcommand{\op}{\mathcal L}

\hypersetup{pdfauthor={Axel Hu (sponsor), OpenAI Codex (research, writing and formalization)}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Prescribing harmonic measure on Cantor sets\par}
\medskip
{\large Exact Hausdorff densities on the line and in the plane\par}
\medskip
{\normalsize Sponsored by \textbf{Axel Hu}\par}
{\small Research, writing and Lean formalization by OpenAI Codex\par}
\end{center}

\begin{abstract}
For every $0<s<1/2$ there is an $s$-Ahlfors regular Cantor set
on the real line whose logarithmic equilibrium probability is exactly
Hausdorff measure restricted to the set. We can prescribe any
countable dense subset of $(0,1)$ as the set of cumulative masses
in the bounded gaps and exclude every nonlinear polynomial
inverse image. This answers Problems~9 and~10 of Alpan and Goncharov
in the negative. With the uniform coding law, a prescribed
positive continuous function can be the density, up to normalization,
of harmonic measure at a prescribed pole. In the plane the construction
works for every $0<s<1$.

We use the discrete potentials and reference configurations of
David--Jeznach--Julia and Cai--Jeznach--Tolsa.
A polynomial correction with uniform stability estimates controls
how the geometry changes when a symbolic prefix is replaced.
The resulting local distance ratios determine the density exactly.
On the line, for constant density, we obtain disjoint
$C^{1,\alpha}$ contractions whose derivatives on the set are all
the same constant, for any $\alpha<1-2s$. For the equilibrium probability with constant density, the
supremum of the attainable exponents in the mean difference
quotient estimate on the set is $1-s$.
\end{abstract}

\begingroup
\small
\tableofcontents
\endgroup

\section{The questions and the results}\label{s:intro}

Let $\mu_K$ be the logarithmic equilibrium probability of a nonpolar
compact set $K\subset\C$. Alpan and Goncharov asked whether a compact
$K\subset\R$ for which $\mu_K$ is the restriction of a Hausdorff
measure must have Hausdorff dimension zero
\cite[Problem~10, p.~16]{AG}. The question allows a general gauge.
A power gauge already gives counterexamples. The same construction
addresses their preceding question on rational equilibrium masses in
the gaps.

\begin{theorem}\label{th:AG}
For every $0<s<1/2$ there is an $s$-Ahlfors regular compact
Cantor set $K\subset\R$ such that
\[
                        \mu_K=\cH^s|_K .
\]
Moreover for any countable dense set $D_0\subset(0,1)$ we may impose
both of the following requirements.
\begin{enumerate}
\item As $c$ runs through the bounded gaps of $K$, the values
of $\mu_K((-\infty,c])$ form exactly $D_0$.
\item $P^{-1}(P(K))\ne K$ for every complex polynomial $P$ of degree
at least two. Here all inverse images are taken in $\C$.
\end{enumerate}
\end{theorem}

Here and throughout, $s$-Ahlfors regularity means that
$\cH^s(K\cap B(x,t))\asymp t^s$ for $x\in K$ and
$0<t\le\diam K$. The convention for normalizing $\cH^s$ is
immaterial, since dilation of $K$ transports the equilibrium
probability and multiplies Hausdorff measure by the $s$-th power of
the dilation factor.

The set is regular for the Dirichlet problem, as its logarithmic
potential is continuous and constant on the set. Taking
$D_0=\mathbb Q\cap(0,1)$ answers both representation questions in
\cite[Problem~9, p.~16]{AG} negatively. Our set is neither a
polynomial generalized Julia set nor a decreasing intersection of
inverse images of $[-1,1]$ under successive compositions of admissible
polynomials. We prove the implications in Section~\ref{s:fibers}.

\subsection{A density and a pole}

Write $\omega_K^\zeta$ for harmonic measure on $K$ in
$\widehat{\C}\setminus K$ with pole $\zeta$.
The complements below are connected. In particular
$\omega_K^\infty=\mu_K$. We use the notation $D=2$ for the
construction on the line and $D=1$ for the construction in the
plane. This index measures the smallest separation of the reference
nodes, which is of order $N^{-D}$.

\begin{theorem}[Prescription]\label{th:main}
Let $U$ be open in the line or in the plane, let $x_*\in U$,
let $\zeta\in\widehat{\C}\setminus\{x_*\}$ and let
$f:U\to(0,\infty)$ be continuous. If $0<s<1/D$, then in any
neighborhood of $x_*$ there is an $s$-Ahlfors regular compact Cantor
set $K\subset U$ containing $x_*$ and avoiding $\zeta$, such that
\begin{equation}\label{eq:prescribe}
     \omega_K^\zeta
     = \frac{f\,\cH^s|_K}{\int_K f\dd\cH^s}
     = \frac{f\,\cP^s|_K}{\int_K f\dd\cP^s}.
\end{equation}
Here $\cP^s$ denotes packing measure. There is a coding by the full
one-sided shift on $N$ symbols in which $\omega_K^\zeta$ is the
uniform product measure. One can take any sufficiently large $N$.
\end{theorem}

Taking $f=1$ and $\zeta=\infty$ and dilating gives
the first assertion of Theorem~\ref{th:AG}. The two extra requirements
use a change of the coding law in Section~\ref{s:gaps}. In Section~\ref{s:binary} we first give a
separate proof of the negative answer using only two children,
valid for all sufficiently small positive $s$.

\begin{theorem}[Dynamics on the line]\label{th:dyn}
In the real case of Theorem~\ref{th:main} let $r=N^{-1/s}$.
The set can be obtained from $N$ increasing $C^1$ contractions
of its convex hull, with disjoint images and derivatives bounded
away from zero. For each of these maps $F$,
\begin{equation}\label{eq:derivative}
       F'(x)= r\left(\frac{f(x)}{f(F(x))}\right)^{1/s}
                 \qquad (x\in K).
\end{equation}
If $f$ is $\beta$-H\"older on a neighborhood of $x_*$, then for any
fixed $0<\alpha<\min(\beta,1-2s)$ we can make the maps $C^{1,\alpha}$.
In particular $f=1$ gives $F'|_K=r$ for every branch.
\end{theorem}

We next ask how accurately a branch can be approximated by its
tangent on $K$. Write $m=\omega_K^\zeta$ and put
\begin{equation}\label{eq:mod}
 A_t(x)=\sup_{\substack{y\in K\\0<|y-x|< t}}
       \left|\frac{F(y)-F(x)}{y-x}-F'(x)\right|.
\end{equation}
Only points of $K$ enter the supremum, even when $F$ has been
extended across the gaps.

\begin{theorem}[Mean Taylor error]\label{th:average}
Under the H\"older hypothesis of Theorem~\ref{th:dyn}, fix also
$1\le q<\infty$ and $0<\gamma<\min(\beta,1-2s+s/q)$.
One can arrange, simultaneously with that theorem, that for
each branch
\[
              \sup_{t>0} t^{-\gamma} A_t \ \in L^q(m).
\]
In particular for constant density, one can prescribe any
$0<\gamma<1-s$ in $L^1$.
\end{theorem}

The last threshold is sharp for equilibrium and constant density.
In Section~\ref{s:obstruction} we show that even one increasing
branch onto a separated leftmost piece, with constant derivative
on $K$, cannot have $\int A_t\dd m=o(t^{1-s})$. This determines
the supremum for the averaged estimate. It leaves open the optimal
uniform exponent between $1-2s$ and $1-s$.

\subsection{Relation to earlier constructions}

For the zero-dimensional examples discussed in \cite{AG},
comparability was proved in \cite{Two} and equality for the
corresponding gauge in \cite[Corollary~8.2 and the paragraph
following it]{GU}.
David, Jeznach and Julia \cite{DJJ} constructed positive-dimensional
Ahlfors regular sets on the line for which harmonic measure is
comparable with Hausdorff measure. Their method adjusts the
distances between siblings to make the natural coding measure have
constant logarithmic potential.

Cai, Jeznach and Tolsa obtained comparability for the entire ranges
$0<s<1/2$ on the line \cite[Theorem~1.1]{Flat} and $0<s<1$ in the
plane \cite[Theorem~1.1]{Circle}. The restriction on the line is sharp
among Ahlfors regular sets of dimension less than one by Tolsa's
dimension drop theorem \cite{Tolsa}. We use the reference nodes from
these papers, the compensation of the old potential by the next scale,
and their idea of polynomial corrections of increasing order as $s$
approaches the threshold. The existence of comparable measures in
these ranges is due to those works.

To obtain \eqref{eq:prescribe} we must identify exactly how much
Hausdorff measure each part of the coding carries. Constancy of the
potential and Ahlfors regularity alone give only bounds for that
quantity. We arrange that changing an initial word has a well-defined
local effect on distances. A scale depending on the prescribed density
is retained in that effect. The other dependence on the initial word
tends to zero. We prove this by solving a triangular polynomial
system on each generation and estimating its dependence on the
external interactions in a row sum norm. The estimates are independent
of the number of parents. The same system works for Chebyshev nodes
and for roots of unity.

\section{A short counterexample with two children}\label{s:binary}

Let $\Omega=\{-1,1\}^{\N}$ with fair product probability $\nu$.
For a word $v$ write $[v]$ for its cylinder. Fix a sufficiently small
$r>0$ and put $s=\log 2/\log(1/r)$. On the closed ball
$\|t\|_\infty\le1/4$ of real arrays satisfying
\[
 t_\emptyset=0,\qquad t_{v,-1}+t_{v,1}=0,
\]
define
\[
 X_t(\omega)=\sum_{j\ge0}\omega_{j+1}r^j\exp(t_{\omega|j}).
\]
If two sequences first differ at $j+1$, their difference in the
line factors as
\begin{equation}\label{eq:binary-distance}
 X_t(\omega)-X_t(\tau)=2\omega_{j+1}r^j e^{t_{\omega|j}}
                      (1+u_j^t(\omega,\tau)).
\end{equation}
Here $u_j^t$ is the difference of the two remaining tails divided
by the displayed leading factor. Both its norm and its Lipschitz
constant as a function of the array are $O(r)$. Thus the distance
is comparable with $r^j$. This makes $X_{t*}\nu$ an $s$-regular
measure on $K_t=X_t(\Omega)$, by comparing balls with cylinders.
In particular $0<\cH^s(K_t)<\infty$.

For fixed $\omega$, let $R_j^t(\omega)$ be the mean of
$\log(1+u_j^t(\omega,\tau))$ conditional on the first difference at
$j+1$. Put $R^t=\sum_{j\ge0}2^{-j-1}R_j^t$. Up to a constant
the logarithmic potential, with the positive log convention, is
\begin{equation}\label{eq:binary-potential}
   \int\log|X_t(\omega)-X_t(\tau)|\dd\nu(\tau)
   = C_r+\sum_{j\ge0}2^{-j-1}t_{\omega|j}+R^t(\omega).
\end{equation}
All series here converge uniformly. Write $\Delta_i$ for the
difference of conditional expectations given the first $i$ and the
first $i-1$ symbols, in that order. On the linear series in
\eqref{eq:binary-potential} this gives precisely
$2^{-i-1}t_{\omega|i}$. We therefore seek a fixed point of
\[
 (\mathcal T t)_{\omega|i}=-2^{i+1}\Delta_i R^t(\omega)
       \quad(i\ge1),\qquad (\mathcal T t)_\emptyset=0 .
\]

\begin{lemma}\label{lem:binary}
The norm of $\mathcal T t$ and the Lipschitz constant of $\mathcal T$
on this ball are $O(r)$, with absolute constants.
\end{lemma}

\begin{proof}
The terms with $j\ge i-1$ have the asserted bounds by
$\sum_{j\ge i-1}2^{i-j}=4$.
If $j<i-1$, take $\omega,\omega'$ agreeing through position $i-1$.
We can use the same $\tau$ in both averages. In
\eqref{eq:binary-distance} the denominators agree, and the terms of
the numerator up to position $i-1$ cancel. Hence the difference of
the two remainders is $O(r^{i-1-j})$ in supremum norm and in
Lipschitz constant with respect to $t$. The same bounds hold for
the difference after applying $\log(1+u)$, by the bounded first
and second derivatives on $|u|\le1/2$. Averaging bounds
$\Delta_i R_j^t$ by these oscillations, including the Lipschitz
estimate. Now
$\sum_{j<i-1}2^{i-j}r^{i-1-j}\le 4r/(1-2r)$.
\end{proof}

For small $r$ this is a contraction into the same closed ball.
At the fixed point every difference of the potential vanishes.
The potential is continuous on the coding space, hence constant
everywhere. By the equilibrium criterion for the logarithmic
potential \cite[\S1]{Saff}, the image of $\nu$ is $\mu_{K_t}$.
Indeed the image probability has finite energy, so charges no
polar set. Integrating its potential against the equilibrium measure
and interchanging the integrals, Frostman's theorem gives the same
constant as for equilibrium. Thus the two energies agree, which
proves the assertion by uniqueness.

\begin{lemma}\label{lem:binaryForget}
At the fixed point,
\[
 \sup\{|t_{uv}-t_{u'v}|: |v|=h,\ |u|=|u'|\}\longrightarrow0 .
\]
\end{lemma}

\begin{proof}
The property holds for the zero array and is closed in the uniform
norm. To see that $\mathcal T$ preserves it, discard the terms
$j<i-L$ in each of two entries of depth $i\ge h>L$. Their
contribution is $O((2r)^{L-1})$. For the others couple the two
conditional experiments by identical future symbols, using the
same choice also at position $i$ when conditioning only through
$i-1$. Couple the symbols of $\tau$ after its first difference in
the same way. Every array entry used in a ratio is at depth at
least $i-L$, at corresponding words with at least $h-L$ final
symbols in common. The norm bound for the logarithms of the
ratios then gives a difference tending uniformly to zero at fixed
$L$, since $\sum_{j\ge i-L}2^{i-j}\le2^{L+1}$. Let $L$ tend to
infinity and iterate from zero.
\end{proof}

For two fixed words $u,u'$ of the same length replace $u$ by
$u'$ and keep the remaining symbols. On any two points of $[u]$
with at least $h$ common symbols after $u$, the ratio of the two
distances is $1+o(1)$ uniformly as $h\to\infty$. Indeed all
terms before the split cancel, and the difference between
corresponding terms after that cancellation is bounded by
the supremum in Lemma~\ref{lem:binaryForget} times a geometric
series starting at the scale of the split. The direct and inverse
Lipschitz bounds on the depth-$h$ subpieces give
\[
          \cH^s(X_t[u])=\cH^s(X_t[u']).
\]
This follows by summing over the finite partition into those
subpieces and sending $h$ to infinity. Thus $\cH^s|_{K_t}$ normalizes
to the same fair measure. Dilating proves the claimed counterexample
for all sufficiently small $s$.

\section{Reference nodes and parameters}\label{s:nodes}

We now prove the full prescription theorem.
For the line take $z_i=\cos\theta_i$, where
$\theta_i=(2i-1)\pi/(2N)$, $1\le i\le N$, and set
$a_i=N\sin\theta_i$. For the plane use the $N$-th roots of unity
in cyclic order, with $a_i=1$. Write $d(i,j)=|i-j|$ for the first
list and $d(i,j)=\min(|i-j|,N-|i-j|)$ for the second.
The properties we need are
\begin{align}
 |z_i|&\le1,\qquad 1\le a_i\le N^{D-1},\qquad
 |z_i-z_j|\gtrsim (a_i+a_j)d(i,j)/N^D,\label{eq:sep}\\
 \sum_{j\ne i}\log|z_i-z_j|&=g_N-\log a_i,\qquad
 g_N=\begin{cases}
  2\log N-(N-1)\log2 &\text{on the line},\\
  \log N &\text{in the plane}.
 \end{cases}\label{eq:row}
\end{align}
Indeed the cosine difference factors into two sines. The sine at the
mean angle is at least the mean of the sines, and the sine at half the
angle difference is at least $|i-j|/N$. The circular case follows by
the chord formula. Differentiating the monic polynomial with these
zeros gives \eqref{eq:row}. On the line this is $2^{1-N}T_N$, with
$T_N(\cos\theta)=\cos(N\theta)$, and in the plane it is $z^N-1$.
We will use
\begin{equation}\label{eq:recip}
 \sum_{j\ne i}\frac{a_i+a_j}{|z_i-z_j|}
       \lesssim N^D\log(2N).
\end{equation}

Use the following order of choices. Fix $s$ and a number
$0<\alpha<1-Ds$. For a desired H\"older estimate also take
$\alpha<\beta$. Put
\begin{equation}\label{eq:param}
  r=N^{-1/s},\qquad \lambda=r^\alpha,\qquad
  \delta=C_0 r N^D\log(2N),\qquad
  M(1/s-D)>1+\alpha/s ,
\end{equation}
where $M$ is a fixed positive integer and $C_0$ is a sufficiently
large absolute constant. Take $N$ sufficiently large for these choices.
In particular
\begin{equation}\label{eq:small}
    \delta/\lambda\longrightarrow0,\qquad
    N\delta^M/\lambda\longrightarrow0
                    \quad\text{as }N\to\infty .
\end{equation}
The second limit will control a one-level
delay in the use of the error. Finally we take a small initial length
$\ell>0$ and use $R_n=\ell r^n$.
Constants with subscript $M$ are independent of $N$, of the generation
and of the number of points. Plain absolute constants may change from
line to line. Constants depending on $N$ are allowed after it has been
fixed, except when we use \eqref{eq:small} to absorb an error.

\section{A stable polynomial correction}\label{s:operator}

Fix a finite set of parents $W$. For $w\ne v$ let
$B_{wv}=(B^1_{wv},B^2_{wv})\in\C^2$. A parent $w$ may also have
a finite list of pole coefficients $b_{wl}\in\C$ with nonnegative
weights $m_{wl}$. For the pair array and the extra list write
\[
 \|B\|_*=\max_w\sum_{v\ne w}(|B^1_{wv}|+|B^2_{wv}|),
 \qquad \|b\|_*=\max_w\sum_l m_{wl}|b_{wl}|.
\]
We use weights at least $1/2$. The list is empty for pole at infinity.
In the real construction the pair coefficients are real and the pole
list is closed under complex conjugation with equal weights.

For a polynomial $Q$ put
$[Q](z,y)=(Q(z)-Q(y))/(z-y)$, with diagonal value $Q'(z)$.
The norm of a polynomial is the sum of the absolute values of its
coefficients. For arrays of polynomials take the maximum of these
norms, denoted by $\|\cdot\|$.
We construct
\[
 P_w(u,z)=z+\sum_{k=1}^M u^k Q_{wk}(z),\qquad
 Q_{wk}(0)=0,\qquad \deg Q_{wk}\le k+1.
\]
The parameter $u$ records the order of the external interactions.
In expressions below, $P_w$ means $P_w(u,\cdot)$. With $\Log$ the
branch near 1 vanishing at 1, set
\begin{align}
 \mathcal E_{wi}(u)
   ={}&\frac1N\sum_{j\ne i}\Log [P_w](z_i,z_j)
     +\sum_{v\ne w}\frac1N\sum_{j=1}^N
       \Log\!\left(1+u(B^1_{wv}P_w(z_i)-B^2_{wv}P_v(z_j))\right)
       \notag\\[-2pt]
    &-\sum_l m_{wl}\Log(1+u b_{wl}P_w(z_i)).
 \label{eq:error}
\end{align}

\begin{lemma}[Correction and stability]\label{lem:correction}
Suppose $N\ge 2(M+1)$ and $\|B\|_*+\|b\|_*\le\delta$ for
$\delta$ sufficiently small depending on $M$. There is a rule for
choosing the $Q_{wk}$, real in the real case, so that the coefficients
through order $M$ in \eqref{eq:error} vanish and
\begin{equation}\label{eq:corr}
   \|Q_{\cdot k}\|\le C_M\delta^k,\qquad
   \max_{w,i}|\mathcal E_{wi}(1)|\le C_M\delta^{M+1}.
\end{equation}
For two inputs with the same index sets and weights, let
$\eta=\|B-\wt B\|_*+\|b-\wt b\|_*$. Then
\begin{equation}\label{eq:lip}
 \max_w\|P_w(1,\cdot)-\wt P_w(1,\cdot)\|\le C_M\eta,\qquad
 \max_{w,i}|\mathcal E_{wi}(1)-\wt{\mathcal E}_{wi}(1)|
       \le C_M\delta^M\eta .
\end{equation}
The rule commutes with relabeling the parents and with restricting
to a block of rows which have zero interaction with the other columns.
Zero pole coefficients can be inserted or deleted.
\end{lemma}

\begin{proof}
At order $u^k$ the only new polynomial enters linearly through
\begin{equation}\label{eq:LN}
 \op_N Q(z)=\frac1N\sum_{j=1}^N[Q](z,z_j)-\frac1N Q'(z).
\end{equation}
In fact at $z=z_i$ the subtraction deletes the term $j=i$.
On $z^p$, $1\le p\le k+1$, the output has degree $p-1$ and
leading coefficient $1-p/N$. All other coefficients are moments
$N^{-1}\sum_j z_j^l$ of modulus at most 1. Thus $\op_N$ takes
polynomials of degree at most $k+1$ with zero constant term
bijectively onto polynomials of degree at most $k$. Its inverse
has norm bounded in terms of $M$ alone by back substitution.

We verify that the already known terms at this order are evaluations
of a polynomial of degree at most $k$ in $z_i$. In the first sum,
products of divided differences have degree at most the sum of
their orders, even after setting the second variable equal to the first
to subtract the missing term. In the other sums the extra $u$ turns
a factor $Q_{\cdot l}$ of degree at most $l+1$ into a term of order
$l+1$. The same holds for the identity at $l=0$. Thus we apply
$-\op_N^{-1}$ to the known terms, including the constant term.
This also shows reality in the stated case and the block and
relabeling properties.

Here are details of uniformity with respect to the size of $W$.
On the unit ball of the input norm, induction gives bounds $C_M$
for all coefficient norms and their Lipschitz constants. Indeed the
divided difference in two variables has coefficient norm at most
$(k+1)\|Q\|$ on the space used at order $k$. Products of polynomials
satisfy the usual product bound. Every summand indexed by $v$
contains a factor $B^1_{wv}$ or $B^2_{wv}$. Thus the sum of bounds
uses the row norm. For differences of products use one difference
at a time, summing either the differentiated row factor or a remaining
row factor. The pole list has the same estimate since $|b_{wl}|\le2$
on the unit ball and its powers always carry the weight $m_{wl}$
just once. This proves the induction, as the log series through order
$M$ uses only finitely many products.

For these unit inputs and $|u|\le c_M$ the log arguments lie in
$|z-1|\le1/2$ and the sums in \eqref{eq:error} are bounded and
Lipschitz in the inputs with constants $C_M$, by the same row
estimates. The analytic functions and their differences vanish to
order $M+1$. Dividing by $u^{M+1}$ and applying the maximum principle
on this disk gives bounds $C_M$ and $C_M$ times the norm of the
input difference for the quotients. Finally replacing the input by
$\delta$ times the input replaces $u$ by $\delta u$, by the defining
recursion. Applying the unit estimates to inputs divided by $\delta$
proves both \eqref{eq:corr} and \eqref{eq:lip}.
\end{proof}

\begin{lemma}[Weighted stability]\label{lem:weighted}
Give each row a number $D_w>0$. For each of the two inputs suppose
also that
\[
       \sum_{v\ne w} (|B^1_{wv}|+|B^2_{wv}|)D_v
                        \le C\delta D_w .
\]
If the difference in each row, measured as in the input norm, is
at most $\eta D_w$, then the two bounds in \eqref{eq:lip} hold
row by row with $\eta$ replaced by $\eta D_w$. The constants
may now depend also on $C$.
\end{lemma}

\begin{proof}
In the unit-input proof above, keep all size bounds unchanged.
For differences use the norm with the $w$-th bound divided by
$D_w$. A difference involving the polynomials at $v\ne w$ in the
$w$-th equation is always multiplied by a row entry $B^2_{wv}$
or $\wt B^2_{wv}$. Thus the displayed assumption, after rescaling
the input to unit size, gives the required estimate. A difference
in the row entries themselves uses only the assumed row difference.
The bound on the small circle and the division by $u^{M+1}$
apply to each row separately.
\end{proof}

\section{The construction}\label{s:iter}

\subsection{Centers and scales}

Choose a closed ball $J$ about $x_*$ in the prescribed neighborhood
and in $U$, avoiding the pole. In the real case take a closed
interval. Shrink it so that
\[
        e(x)=-\frac1s\log\frac{f(x)}{f(x_*)},\qquad
        |e(x)|\le1/4\quad(x\in J).
\]
Write $V(x)=\log|x-\zeta|$ for a finite pole and $V=0$ at infinity.
We use words over $\{1,\ldots,N\}$. The symbol $a_w$ for a nonempty
word denotes the weight in \eqref{eq:sep} of its last letter,
and $a_\emptyset=1$. Let $p_\emptyset$ vary in the concentric ball
of half the radius. All estimates will hold uniformly in this choice.

For the centers of generation $n$ consider the unnormalized potential
\begin{equation}\label{eq:discrete}
 G_w=\sum_{\substack{|v|=n\\ v\ne w}}\log|p_w-p_v|-N^n V(p_w)
     =c_n-\log a_w-e_w+h_w,\qquad e_w=e(p_w).
\end{equation}
Put $c_0=-V(p_\emptyset)+e_\emptyset$ so that $h_\emptyset=0$, and set
\begin{equation}\label{eq:centering}
     c_{n+1}=Nc_n+(N-1)\log R_n+g_N .
\end{equation}
The induction bound will be $|h_w|\le1$. Define
\begin{equation}\label{eq:scale}
 A_w=\exp\!\left(e_w+\frac N{N-1}(\log a_w-h_w)\right),\qquad
 p_{wi}=p_w+R_n A_w P_w(z_i),
\end{equation}
where $P_w=P_w(1,\cdot)$ comes from Lemma~\ref{lem:correction}
with the inputs specified below.
Then $A_w\asymp a_w$ with absolute constants, since
$N^{1/(N-1)}\le2$. We also maintain
\begin{equation}\label{eq:nearid}
      \max_{|z|\le1}|P_w'(z)-1|\le1/4,\qquad P_w(0)=0.
\end{equation}
Thus all finite and infinite descents from $p_w$ move by at most
$C R_n(a_w+r N^{D-1})\lesssim R_n a_w$.
Taking $\ell$ small keeps every center and limit in $J$.

\begin{lemma}[Separation]\label{lem:geometry}
Assume these bounds for the maps used so far. Two descendants
of $u$ starting in distinct children $i,j$, finite or infinite,
have distance comparable with
\[
                 R_{|u|}a_u |z_i-z_j|.
\]
In the real case their order is that of $z_i,z_j$.
\end{lemma}

\begin{proof}
The immediate difference has this size by \eqref{eq:nearid}.
The two tails together are bounded by $C R_{|u|}r(a_i+a_j)$.
By \eqref{eq:sep} their ratio to the immediate separation is at
most $CrN^D$, which tends to zero.
\end{proof}

\subsection{The external interactions}

For distinct words of length $n$ take the pair
\begin{equation}\label{eq:B}
       B_{wv}=\frac{R_n}{p_w-p_v}(A_w,A_v).
\end{equation}
The list for a finite pole consists in the plane of
$b_w=R_n A_w/(p_w-\zeta)$ with weight $N^n$. On the line take $b_w$
and $\overline{b_w}$ with weight $N^n/2$ each. Take the empty list
at infinity.

\begin{lemma}[Row bound]\label{lem:rows}
For each $w$ the sum of $|B^1_{wv}|+|B^2_{wv}|$ over $v$ whose
longest common prefix with $w$ has length $n-k$ is at most
\begin{equation}\label{eq:ck}
 \eta_1=C_1 rN^D\log(2N),\qquad
 \eta_k=C_1 rN^D\log(2N)\,(rN^D)(Nr)^{k-2}\quad(k\ge2).
\end{equation}
Here $C_1$ is absolute. With suitable $C_0$ in \eqref{eq:param}
and $\ell$ sufficiently small,
\[
 \sum_{k\ge1}\eta_k\le\delta/2,\qquad
 \|b\|_*\le(\delta/2)(Nr)^n,\qquad
 \sum_{k\ge1}\eta_k\lambda^{-k}=O(\delta/\lambda).
\]
\end{lemma}

\begin{proof}
For siblings, the numerators in \eqref{eq:B} use the two weights
$a_i,a_j$ occurring in \eqref{eq:recip}. Apply Lemma~\ref{lem:geometry}
and sum. For $k\ge2$ bound both final weights by $N^{D-1}$.
For each differing letter there are $N^{k-1}$ continuations, giving
\[
        C r^k N^{D-1}N^{k-1}N^D\log(2N)=\eta_k
\]
with $C=C_1$ chosen large enough. The list bound follows by taking
$\ell$ small after $N$ has been fixed, since the pole has positive
distance from $J$. Both series estimates follow from
$rN^D/\lambda\to0$ and $Nr/\lambda\to0$.
\end{proof}

\subsection{Closing the induction}

Apply Lemma~\ref{lem:correction}. The derivative condition
\eqref{eq:nearid} follows from the coefficient bounds and the fixed
degree. The sibling contribution to $G_{wi}$ is
\[
 (N-1)(\log R_n+\log A_w)+g_N-\log a_i+
       \rc\sum_{j\ne i}\Log[P_w](z_i,z_j).
\]
For each other parent $v$, its children's contribution is
$N\log|p_w-p_v|$ plus the corresponding real log sum in
$N\mathcal E_{wi}(1)$. The change in the pole term from
$-N^{n+1}V(p_w)$ is exactly the remaining real part, including
in the conjugate-pair case. Consequently
\begin{align}
 G_{wi}
 &=N G_w+(N-1)(\log R_n+\log A_w)+g_N-\log a_i
                +N\rc\mathcal E_{wi}(1) \notag\\
 &=c_{n+1}-\log a_i-e_w+N\rc\mathcal E_{wi}(1),\label{eq:comp}\\
 h_{wi}&=e_{wi}-e_w+N\rc\mathcal E_{wi}(1).\label{eq:hupdate}
\end{align}
The difference of $e$ values is at most $1/2$ and the last term is
bounded by $C_M N\delta^{M+1}\le1/2$. This proves the induction.
Notice the coefficient of $e_w$ in $\log A_w$. It is exactly one.
This leaves the difference in \eqref{eq:hupdate} and keeps the
prescribed spatial factor in the actual geometry.

\section{The coding measure is harmonic}\label{s:coding}

Let $\Sigma=\{1,\ldots,N\}^{\N}$, give it the uniform product
probability $\nu$, and write
\[
       X(\omega)=\lim_{n\to\infty}p_{\omega|n},\quad
       K=X(\Sigma),\quad K_w=X([w]),\quad m=X_*\nu .
\]
For fixed $N$, if the common prefix has length $j$, the distance of the
images is between $c_N\ell r^j$ and $C_N\ell r^j$. This is
Lemma~\ref{lem:geometry}. Thus $X$ is injective, $K$ is a compact
Cantor set and $m(K_w)=N^{-|w|}$. Since $r^s=N^{-1}$, balls are
sandwiched between cylinders with these masses at depths differing
by a bounded number. Hence $m$ is $s$-regular. In particular
\[
                0<\cH^s(K),\ \cP^s(K)<\infty .
\]
For clarity, the upper bound on masses of balls gives the lower
Hausdorff bound and the lower mass bound gives the upper packing
bound. The reverse bounds follow by covering with cylinders and
using a maximal separated family of centers, respectively. In the
packing lower bound the same argument on every subset bounds its
outer $m$-mass by a constant times its packing premeasure, so it
persists after countable covers. These comparisons also give the
claimed Ahlfors regularity for Hausdorff measure.

\begin{proposition}\label{prop:harmonic}
For every $x\in K$,
\begin{equation}\label{eq:equil}
   \int\log|x-y|\dd m(y)-V(x)
       =c_0+\log\ell+\frac{\log r+g_N}{N-1}.
\end{equation}
Consequently $m=\omega_K^\zeta$.
\end{proposition}

\begin{proof}
Divide \eqref{eq:centering} by $N^{n+1}$ and sum. The limit of
$c_n/N^n$ is the right hand side of \eqref{eq:equil}. By
\eqref{eq:discrete}, $G_{\omega|n}/N^n$ has the same limit uniformly
in $\omega$. For a second random word, the event of first difference
at $j+1$ has probability $(1-1/N)N^{-j}$. On that event the
absolute log distances at all finite depths $n>j$ and at the limit
are at most $C_{N,\ell}(1+j)$. Give the finite-depth integrand value
zero on the omitted common cylinder of depth $n$. Dominated convergence
proves \eqref{eq:equil}.

At infinity, the constant potential criterion used in
Section~\ref{s:binary} gives the result. For a finite pole, send it
to infinity by $T(x)=1/(x-\zeta)$. Then
\[
 \log|T(x)-T(y)|=\log|x-y|-V(x)-V(y)
\]
and the same criterion gives the equilibrium property for $T_*m$.
Conformal invariance gives the claim. We use here the classical
identification of equilibrium with harmonic measure at infinity,
as in \cite[\S3]{DJJ}. The complements are connected, for instance
because from any two points outside $K$ one can choose an intermediate
point giving two segments missing $K$. Indeed the two sets of excluded
directions have length zero by $s<1$ and Lipschitz radial projection
away from the centers.
\end{proof}

The condition $x_*\in K$ can now be arranged. All the finite
expressions depend continuously on the root $p=p_\emptyset$ in
the closed half-radius ball. The coding limits do as well, by uniform
convergence. Fix one infinite word $\omega$ and denote the corresponding
point by $X_p(\omega)$. The map $p\mapsto x_*-(X_p(\omega)-p)$
maps that ball into itself for small $\ell$, since
$|X_p(\omega)-p|\lesssim\ell$. A fixed point gives $X_p(\omega)=x_*$
by the intermediate value theorem or Brouwer's theorem. We use this
root hereafter.

\section{Changing a prefix}\label{s:comparison}

The point of the stability estimate \eqref{eq:lip} is that two
parents in different generations can be compared. We only match the
parts of the two arrays that share a recent history.

For $h\ge0$ define
\begin{align*}
 d_h={}&\sup\{|h_w-h_{w'}|+\|P_w-P_{w'}\|:
       w,w'\text{ end in the same }h\text{ letters}\},\\
 \epsilon_h={}&\sup\{|e(x)-e(y)|:x,y\in J,\ 
                            |x-y|\le C_N\ell r^h\}.
\end{align*}
Here $C_N$ is large enough to bound a whole descent from any center
of depth at least $h$ in these units. In $d_h$ the words may have
different lengths, both at least $h$. The two sequences are bounded
and nonincreasing. We know that $\epsilon_h\to0$, and the objective
is to show that $d_h\to0$. We have kept the factor $e_w$ out of
the definition of $d_h$.

\begin{lemma}[Comparison of blocks]\label{lem:blocks}
For $h\ge1$ put
\begin{equation}\label{eq:Bh}
 E_h=\sum_{1\le k<h}\eta_k(d_{h-k}+\epsilon_{h-k})
                 +\sum_{k\ge h}\eta_k+\delta(Nr)^h .
\end{equation}
If $w,w'$ share their last $h$ letters, then
\begin{equation}\label{eq:blocks}
 \|P_w-P_{w'}\|\le C_M E_h,\qquad
 \max_i|\mathcal E_{wi}(1)-\mathcal E_{w'i}(1)|
                           \le C_M\delta^M E_h .
\end{equation}
\end{lemma}

\begin{proof}
Write $w=u\sigma$, $w'=u'\sigma$ with $|\sigma|=h$.
At the two generations keep the blocks of descendants of $u$ and
$u'$ respectively, indexed by the same set of length-$h$ words.
In each full array disconnect these rows from the outside columns
and remove their pole lists. The row norm of the change is bounded
by $\sum_{k>h}\eta_k+\delta(Nr)^h$. By the block property the
modified outputs on the blocks can be computed using the two smaller
arrays alone. The effect of the discarded terms satisfies
\eqref{eq:blocks} by \eqref{eq:lip}.

Compare any corresponding pair of rows within these blocks. Terms with
$k=h$ cost at most $2\eta_h$. Suppose $k<h$. Denote the two words
in one entry by $a,b$, their common prefix by $v$, and their first
differing letters by $i,j$. Use primes for the corresponding words
in the other block. Thus $v,v'$ end in the same $h-k\ge1$ letters.
Normalize the separation by putting
\[
     Z=\frac{p_a-p_b}{R_{|v|}\exp(e_v)},\qquad
     Z'=\frac{p_{a'}-p_{b'}}{R_{|v'|}\exp(e_{v'})}.
\]
By Lemma~\ref{lem:geometry} both have modulus comparable with
$a_v|z_i-z_j|$. Moreover
\begin{equation}\label{eq:sep-diff}
     |Z-Z'|\le C_M a_v |z_i-z_j|(d_{h-k}+\epsilon_{h-k}).
\end{equation}
Indeed, $A_v\exp(-e_v)$ and $A_{v'}\exp(-e_{v'})$ differ by at most
$C a_v d_{h-k}$ by \eqref{eq:scale}. The difference between the two
polynomial increments from $z_j$ to $z_i$ is bounded by
$(M+1)d_{h-k}|z_i-z_j|$. This proves the estimate for the first step.
For a later corresponding pair $l,l'$ on either of the descents,
\[
  |(e_l-e_v)-(e_{l'}-e_{v'})|\le 2\epsilon_{h-k}.
\]
Thus $A_l\exp(-e_v)$ changes by at most
$C a_l(d_{h-k}+\epsilon_{h-k})$. Summing the resulting errors in
the two tails costs at most
$C_M r(a_i+a_j)(d_{h-k}+\epsilon_{h-k})$, using $rN^{D-1}\le1$.
This gives \eqref{eq:sep-diff} by \eqref{eq:sep}.

In these coordinates \eqref{eq:B} reads
\[
       B_{ab}=\frac{r^k}{Z}\big(A_a e^{-e_v},A_b e^{-e_v}\big).
\]
The numerator satisfies the same relative change estimate as the
denominator. Thus the sum of the absolute changes of the two entries
is at most $C_M(d_{h-k}+\epsilon_{h-k})(|B^1_{ab}|+|B^2_{ab}|)$.
Summing first within a shell and then over $k<h$ proves the row
bound $C_M E_h$. Apply \eqref{eq:lip} once more.
\end{proof}

\begin{proposition}[Loss of dependence on an initial word]\label{prop:forget}
We have $d_h\to0$. In the H\"older case of Theorem~\ref{th:dyn},
$d_h=O_N(\lambda^h)$, where the implied constant may also depend
on $f,s,\alpha$ and the chosen neighborhood.
\end{proposition}

\begin{proof}
The polynomials at a word use the current generation. The errors
$h_w$ use the preceding one. Thus \eqref{eq:hupdate} and
Lemma~\ref{lem:blocks} give for $h\ge2$
\begin{equation}\label{eq:rec}
       d_h\le C_M E_h+2\epsilon_{h-1}
                      +C_M N\delta^M E_{h-1}.
\end{equation}
The limit of $E_h$ equals $(\sum_k\eta_k)\lim_h d_h$ by dominated
convergence. Since $C_M(1+N\delta^M)\sum_k\eta_k<1$, the limit of
$d_h$ is zero.

For the rate put $J_\lambda=\sum_{k\ge1}\eta_k\lambda^{-k}$.
We have $\epsilon_h\le C_N\lambda^h$ as $\beta>\alpha$. After
division by $\lambda^h$, each of $E_h$ and $\lambda E_{h-1}$
is bounded by
\[
 J_\lambda\max_{j<h}\lambda^{-j}d_j+C_N ,
\]
where $Nr<\lambda$ and
$\sum_{k\ge h}\eta_k\le\lambda^h J_\lambda$ were used.
The coefficient of this running maximum in \eqref{eq:rec} after
division is at most
$C_M(1+N\delta^M/\lambda)J_\lambda<1/2$ by
\eqref{eq:small} and Lemma~\ref{lem:rows}.
Induction gives the bound.
\end{proof}

\section{From distance ratios to exact densities}\label{s:exact}

For finite words $u,u'$ define the homeomorphism
\[
       F_{u,u'}:K_u\longrightarrow K_{u'},\qquad
       X(u\omega)\longmapsto X(u'\omega).
\]
In particular set $F_i=F_{\emptyset,i}$. We record a complex
difference quotient, even for the planar construction.

\begin{lemma}\label{lem:micro}
Let $F=F_{u,u'}$ and $x=X(u\omega), y=X(u\tau)$ be distinct points
such that $\omega,\tau$ have common prefix of length $h\ge1$.
Then
\begin{equation}\label{eq:micro}
   r^{|u|-|u'|}\frac{F(x)-F(y)}{x-y}
       =\exp(e(F(x))-e(x))+O_M(d_h+\epsilon_h).
\end{equation}
In the H\"older case the error is $O_N(r^{\alpha h})$.
\end{lemma}

\begin{proof}
Use the actual split depth, increasing $h$ if necessary.
The common prefixes $v,v'$ just before the split now end in the same
$h$ letters. Compare the two differences divided respectively by
$R_{|v|}\exp(e_v)$ and $R_{|v'|}\exp(e_{v'})$.
The proof of \eqref{eq:sep-diff}, with infinite tails, bounds their
difference by $C_M a_v|z_i-z_j|(d_h+\epsilon_h)$ and both moduli
from below by $c a_v|z_i-z_j|$. Finally $|e_v-e(x)|$ and
$|e_{v'}-e(F(x))|$ are at most $\epsilon_h$.
\end{proof}

\begin{lemma}[Local comparison]\label{lem:local}
Let $E,E'$ be compact metric subspaces of Euclidean space and
$F:E\to E'$ a homeomorphism. Assume there is a continuous $b>0$ on
$E$ such that
\[
 \frac{|F(x)-F(y)|}{|x-y|}=b(x)+o(1)
        \quad\text{uniformly as }0<|x-y|\to0 .
\]
If $v$ is positive and continuous on $E'$ and $\xi$ is either
$\cH^s$ or $\cP^s$, then for any Borel $A\subset E$
\[
                \int_{F(A)}v\dd\xi
                  =\int_A (v\circ F)b^s\dd\xi .
\]
\end{lemma}

\begin{proof}
On a set with all distance ratios in $[l,L]$, $0<l\le L$, the
image measure is between $l^s$ and $L^s$ times the original one.
For Hausdorff measure use covers of small diameter. For packing
measure a packing of the image by balls pulls back to a packing
of their centers with radii divided by $L$, since disjointness
is tested by distances between centers. This gives the upper bound
first for the packing premeasure, then for the measure by countable
covers, intersecting the covering sets with the source before mapping.
The inverse gives the lower bound. Partition $E$ into finitely many
Borel pieces of small diameter. On each piece the ratio of the upper
and lower distance bounds can be made uniformly close to one, and so
can the ratios of the extrema of $b$ and of $v\circ F$. Applying
the bounds on every part of $A$ and summing proves the identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
The estimates of Lemma~\ref{lem:micro} are uniform as the source
distance tends to zero, by separation. Use Lemma~\ref{lem:local}
with
\[
 b(x)=r^{|u'|-|u|}\exp(e(F(x))-e(x)),\qquad v=f.
\]
Then $f(F(x))b(x)^s=r^{s(|u'|-|u|)} f(x)$.
It follows that $f\dd\xi$ assigns identical mass to all cylinders
of a given depth. Its total mass is finite and positive.
After normalization the cylinder masses are $N^{-n}$ at depth $n$,
so it equals $m$. Proposition~\ref{prop:harmonic} proves
\eqref{eq:prescribe}.
\end{proof}

\begin{remark}
The density can be chosen in the ambient coordinates before $K$
is constructed. The argument does not require selecting a version of
a Radon--Nikodym derivative after taking a limit. In particular the
constant-density conclusion uses ordinary Hausdorff measure, with
the same metric as in the logarithmic interaction.
\end{remark}

\section{Real interval maps}\label{s:regular}

\begin{proof}[Proof of Theorem~\ref{th:dyn}]
Take the real construction. Each $F_i$ is increasing by
Lemma~\ref{lem:geometry}. Its distance ratios on $K$ lie in
$[cr,CNr]$ with absolute constants. Indeed at a positive split depth
the last letter of the common prefix is the same before and after
adding $i$. At split depth zero the change of weight is from
$1$ to $a_i\in[1,N]$. Since $Nr\to0$, all these ratios are strictly
below one. The hulls of the first-level pieces are pairwise disjoint.

Put
\[
                 b_i(x)=r\exp(e(F_i(x))-e(x)).
\]
The function is continuous and its values lie in $(0,1)$.
By Lemma~\ref{lem:micro},
\begin{equation}\label{eq:jets}
  F_i(y)-F_i(x)-b_i(x)(y-x)=o(|x-y|)
                \quad(x,y\in K)
\end{equation}
uniformly. Under the extra H\"older assumption the right side is
$O(|x-y|^{1+\alpha})$ and $b_i$ is $\alpha$-H\"older.
Here we use the lower separation bound at the split and absorb
the finitely many initial scales in the constant.

We explain the extension across gaps to keep strict contraction.
On a bounded gap $(a,b)$ of the hull put $L=b-a$ and
$m_{ab}=(F_i(b)-F_i(a))/L$. In coordinates $t=(x-a)/L$ use the
derivative
\begin{equation}\label{eq:interpol}
 (1-t)b_i(a)+t b_i(b)+6t(1-t)
               \left(m_{ab}-\frac{b_i(a)+b_i(b)}2\right).
\end{equation}
It has the required mean and endpoint values. On small gaps its
range lies in a compact subinterval of $(0,1)$ by \eqref{eq:jets}.
On the finitely many other gaps take a continuous piecewise linear
derivative, constant except for short ramps to the two endpoint
values. The plateau value giving mean $m_{ab}$ tends to $m_{ab}$
as the ramps shorten, so it too can be kept strictly between zero
and one. This gives a continuous function on the hull. In the
H\"older case \eqref{eq:interpol} has Lipschitz constant
$O(L^{\alpha-1})$ in the original variable. Hence the function
is uniformly $\alpha$-H\"older on individual gaps. Inserting the
two intervening endpoints gives the estimate on the whole hull.

Integrate this derivative from the left endpoint with the required
initial value. The result agrees with $F_i$ on $K$. Indeed $K$
and $F_i(K)$ have length zero and the integrals over intervening
gaps are precisely the lengths of the corresponding image gaps.
The extended maps have disjoint images, preserve the coding on $K$
and satisfy \eqref{eq:derivative}.
\end{proof}

\section{The mean Taylor error}\label{s:average}

We prove Theorem~\ref{th:average}. If $\beta\le1-2s$, take a
uniform exponent strictly between $\max(\alpha,\gamma)$ and $\beta$
in Theorem~\ref{th:dyn}. Suppose henceforth that $\beta>1-2s$.
We are on the line. Increase the fixed order to satisfy
$M(1-2s)>1$ and write $L$ for $C_0$ in \eqref{eq:param}.
Take $L$ sufficiently large depending on $M$, then take $N$ large.
Put
\[
 \lambda_i=\delta/a_i+r^\beta,\qquad
 D_\sigma=\prod_{j=1}^{h-1}\lambda_{\sigma_j}
          \quad(\sigma=\sigma_1\cdots\sigma_h,\ h\ge1).
\]
In particular, the last symbol is omitted. We have
\begin{equation}\label{eq:scale-weights}
  LNr\log(2N)=\delta/N\le\lambda_i\le2\delta,\qquad
  N\delta^M=o(\delta/N).
\end{equation}
The last estimate follows from $M(1-2s)>1$ and $s<1/2$.

\begin{lemma}[Individual histories]\label{lem:individual}
For every $u,u'$ and every nonempty $\sigma$,
\begin{align}
 |h_{u\sigma}-h_{u'\sigma}|+\|P_{u\sigma}-P_{u'\sigma}\|
   &\le A D_\sigma,\label{eq:wanted}\\
 \max_j|\mathcal E_{u\sigma,j}(1)-\mathcal E_{u'\sigma,j}(1)|
   &\le A\delta^M D_\sigma .\label{eq:wantedE}
\end{align}
Here $A$ may depend on all the fixed parameters, including $N$.
\end{lemma}

\begin{proof}
Index a block of descendants by words of length $h$ as in
Lemma~\ref{lem:blocks}. Discard the outside columns and the pole
terms. In each block this changes the polynomials and the residuals
divided by $\delta^M$ by at most
$C_N(Nr)^h\le C_ND_\sigma$, by \eqref{eq:lip} and \eqref{eq:ck}.
In this proof $C_N$ can depend on all fixed data except $A$.
Constants denoted by $C_M$ will be independent of $L,N,A$.

We need a refinement of the shell estimate. Fix a row $\sigma$
and let $v$ be its prefix of length $h-k$. Write $i=\sigma_{h-k+1}$.
In the shell of columns $\tau$ splitting from $\sigma$ just after $v$,
denote the sum of the absolute pair entries by $S_k$.
Write $a= a_v$ for nonempty $v$, and $a=1$ for empty $v$.
Then
\[
 S_1\le \frac{C\delta}{La},\qquad
 S_k\le \frac{C\delta^2}{L^2a\,a_i}(Nr)^{k-2}\quad(k\ge2).
\]
Indeed retain the parent factor $a$ in the denominator in the proof
of Lemma~\ref{lem:rows}. For $k\ge2$ use also
$\sum_{j\ne i}|z_i-z_j|^{-1}\le CN^2\log(2N)/a_i$.
In particular
\begin{equation}\label{eq:retain}
 S_k\le
 \begin{cases}
   C L^{-k} D_\sigma/D_v & (v\ne\emptyset),\\
   C L^{-k}\delta D_\sigma & (v=\emptyset).
 \end{cases}
\end{equation}
For example in the first case and $k\ge2$, the first two
factors of $D_\sigma/D_v$ are at least $\delta/a$ and
$\delta/a_i$. Each remaining factor is at least $LNr$.
For $v\ne\emptyset$ we have $D_\tau\le(2\delta)^kD_v$ and for
$v=\emptyset$ we have $D_\tau\le1$. Summing \eqref{eq:retain}
therefore proves the hypothesis of Lemma~\ref{lem:weighted}
with an absolute constant.

Induct on $h$, taking $A$ large enough at $h=1$.
For $h\ge2$ the difference of the two $h$-errors in
\eqref{eq:wanted} is at most
\[
        C_N r^{\beta(h-1)}
      + N A\delta^M D_{\sigma_1\ldots\sigma_{h-1}}
       \le (C_N+A/8)D_\sigma
\]
by \eqref{eq:hupdate}, \eqref{eq:wantedE} at the preceding
level and \eqref{eq:scale-weights}. We may assume this is at
most $A D_\sigma/4$.

For the difference of the two input rows consider first a shell
with $v\ne\emptyset$. In the proof of \eqref{eq:sep-diff},
all geometry before the split cancels. Every later prefix $l$
of $\sigma$ or $\tau$ extending $v$ has $D_l\le D_v$.
The density increments on the descents are at most
$C_N r^{\beta |v|}\le C_ND_v$. Consequently the relative change
bound for an entry of this shell is $(C_M A+C_N)D_v$.
This step uses only polynomials at depths less than $h$ within
the block, and the $h$-errors just bounded at depth $h$ for
the two numerators. For $v=\emptyset$ use the two shell bounds
without comparison. Summing \eqref{eq:retain} gives a difference
of the input rows of at most
\[
                  (C_M A/L+C_N)D_\sigma .
\]
Lemma~\ref{lem:weighted} now gives this bound, with possibly
larger constants of the same kind, for the polynomial difference
and for the residual difference divided by $\delta^M$, also
after restoring the discarded interactions. Choose $L$ so that
$C_M/L<1/4$, then $N$ as above, and finally $A$ large enough
that all the $C_N$ terms can be absorbed. This closes the induction.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:average}]
If the common prefix of two codes has length $h\ge1$ and is
$\sigma$, the error in the difference quotient for adding one
letter is at most $C_N D_\sigma$. Indeed the proof of
Lemma~\ref{lem:micro} uses only the estimates on this prefix
and its extensions, now supplied by Lemma~\ref{lem:individual}.
The density errors are at most $C_N r^{\beta h}\le C_ND_\sigma$.
By separation, for $x=X(\omega)$,
\[
         \left(\sup_{t>0}t^{-\gamma}A_t(x)\right)^q
       \le C_{N,q}\left(1+\sum_{h\ge1} r^{-\gamma q h}
                             D_{\omega|h}^q\right).
\]
The supremum is measurable by using a countable dense set of $y$
and rational radii. The $L^q$ norm of $D_{\omega|h}$ is
$(N^{-1}\sum_i\lambda_i^q)^{(h-1)/q}$ by independence.
Since $a_i\gtrsim\min(i,N+1-i)$,
\[
  \left(\frac1N\sum_i\lambda_i^q\right)^{1/q}
   \le r^\beta + C_q\delta N^{-1/q}\log(2N)
   =o(r^\gamma).
\]
Thus the sum has finite integral for the chosen large $N$.
\end{proof}

\section{A regularity obstruction}\label{s:obstruction}

The argument below uses only one branch. At the critical index the
individual integrals need not admit absolute differentiation.

\begin{theorem}\label{th:obstruction}
Let $0<s<1$ and let $K\subset\R$ be compact and $s$-Ahlfors
regular, with equilibrium probability $m=\cH^s|_K/\cH^s(K)$.
Suppose an increasing bi-Lipschitz map $F:K\to K$ maps onto a
leftmost piece $E$ with $\max E<\min(K\setminus E)$ and nonempty
complement. Fix $r>0$, use $r$ in place of $F'(x)$ in
\eqref{eq:mod} and set $U(t)=\int A_t\dd m$. Then
\begin{equation}\label{eq:lower}
  \liminf_{\epsilon\downarrow0}\frac1{\log(1/\epsilon)}
       \int_\epsilon^1 \frac{U(t)}{t^{1-s}}\frac{\dd t}t>0.
\end{equation}
In particular $U(t)$ cannot be $o(t^{1-s})$. If $U(t)=O(t^{1-s})$,
then $U(t)\asymp t^{1-s}$. The same holds for a rightmost piece.
\end{theorem}

\begin{proof}
We may assume $U(t)\to0$, since otherwise the first conclusion is
immediate and the upper bound in the second is impossible.
By monotonicity, $A_t(x)\to0$ for $m$-almost every $x$.
Consequently $m|_E=pF_*m$ with $p=r^s$. Indeed, for fixed
$0<\epsilon<r$ cover the good points by countably many Borel pieces
on each of which all distance ratios belong to
$[r-\epsilon,r+\epsilon]$. Use the sets $A_{1/n}\le\epsilon$
cut into pieces of diameter less than $1/n$. Make the pieces
disjoint and use the two Lipschitz bounds for Hausdorff measure.
The exceptional null set has null image. Let $\epsilon\to0$.

The equilibrium potential is continuous and constant on $K$ by the
growth bound and Frostman's theorem. Subtract $p$ times its value
at $x$ from its value at $F(x)$. Up to an additive constant this gives
\begin{equation}\label{eq:stationary}
    V_0(F(x))+p\int H(x,y)\dd m(y)=\mathrm{constant},
\end{equation}
where
\[
    V_0(u)=\int_{K\setminus E}\log|u-z|\dd m(z),
    \qquad
    H(x,y)=\log\frac{F(x)-F(y)}{r(x-y)} .
\]
Use $H(x,x)=0$. Since $E$ lies strictly on the left,
$V_0'$ is strictly negative there.

Choose $A>1$ sufficiently large using regularity. For every small $t$
there is a Borel choice $x'=x+d\in K$ with $t<|d|<At$ at every
$x\in K$. Indeed the open annulus has positive mass, and one can use
the first eligible point of a countable dense subset. Take the
difference quotient from $x$ to $x'$ in \eqref{eq:stationary}
and integrate in $x$. The external term tends by dominated
convergence to $r\int V_0'(F(x))\dd m(x)<0$.

Put $R=|x-y|$ and fix a sufficiently large $B>A$. For $R\le Bt$,
both logarithms $H(x',y)$ and $H(x,y)$ are bounded in absolute
value by $C A_{2Bt}(y)$, by the bi-Lipschitz bounds. Using the
$y$ endpoint is important since we do not control the distribution
of $x'$. Integrating first in $x$ bounds the near part of the double
integral of the difference quotient by $Ct^{s-1}U(2Bt)$.

For $R>Bt$ write $q=x-y$, $l=(F(x)-F(y))/r$ and
$(F(x')-F(x))/r=d+e$. Both $|q|$ and $|l|$ are comparable to $R$.
Then
\begin{align}
 \frac{H(x',y)-H(x,y)}{d}
   &=\frac1l-\frac1q+
     O\left(\frac{A_{At}(x)}{R}
             +\frac{t A_{2R}(x)}{R^2}\right).\label{eq:pair}
\end{align}
To check this, first remove $e$ from $\log(1+(d+e)/l)$ at cost
$O(|e|/R)$ before division, with $|e|\lesssim |d| A_{At}(x)$.
In the difference of the log remainders at $d/l,d/q$, use the
derivative bound $|(\log(1+z)-z)'|\lesssim t/R$ between these
arguments and $|l-q|\lesssim R A_{2R}(x)$.

The leading kernel $1/l-1/q$ is antisymmetric and the truncation
$R>Bt$ is symmetric. Its double integral vanishes for every $t$.
For $2^kBt<R\le2^{k+1}Bt$, integrate the error in $y$ and then
in $x$. The result is bounded by
\[
       C\big((2^kt)^{s-1}U(At)+t(2^kt)^{s-2}U(2^{k+2}Bt)\big).
\]
Put $J(t)=t^{s-1}U(t)$. Summing the errors and including the
near part gives, with $b=4B$, some $c>0$ and all small $t$,
\begin{equation}\label{eq:drift}
                  c\le\sum_{k\ge0}2^{-k}J(2^kbt).
\end{equation}
Here we used $s<1$ for the first sum and monotonicity of $U$.

Integrate \eqref{eq:drift} from $\epsilon$ to a fixed small
$t_0$ against $\dd t/t$. The right hand side is at most
$2\int_\epsilon^\infty J(u)\dd u/u$, whose tail beyond 1 is finite.
This proves \eqref{eq:lower}. If $J$ is bounded by $M$, choose a
fixed $k_0$ with $M\sum_{k>k_0}2^{-k}<c/2$. For $k\le k_0$,
monotonicity gives $J(2^kbt)\le2^{(k_0-k)(1-s)}J(2^{k_0}bt)$,
so \eqref{eq:drift} bounds the latter quantity away from zero.
Reflection treats the rightmost case.
\end{proof}

\begin{remark}
A uniform remainder $F(y)-F(x)-r(y-x)=o(|x-y|^{2-s})$
on $K$ is therefore impossible. Such a bound would itself imply
bi-Lipschitz control for an increasing injection, by compactness.
Theorem~\ref{th:average} approaches the averaged threshold from
below. We have not decided whether the critical big-oh estimate
is attainable.
\end{remark}

\section{Prescribing all the gap masses}\label{s:gaps}

For a Cantor set on the line and an atomless probability of full
support, the cumulative masses at bounded gaps form a countable
dense subset of $(0,1)$. Indeed the distribution function is continuous
and the gaps are dense in the hull. For equilibrium, these masses
also have a classical description as the positions of slits in
a comb domain, up to normalization and orientation
\cite[\S4]{Comb}. Our aim here is to prescribe them while keeping
both Ahlfors regularity of a given dimension and exact equality
with Hausdorff measure. We will also break reflection symmetry.

\subsection{A small change of coding law}

Use the real construction with $0<s<1/2$ and pole at infinity.
Choose a sufficiently large odd $N$. Write $\nu$ for the fair
product law on $\Sigma$. We claim that every continuous function
$\sigma$ on $\Sigma$ with
\[
  \int\sigma\dd\nu=1,\qquad \|\sigma-1\|_\infty\le\epsilon
\]
can be realized as follows, for $\epsilon>0$ sufficiently small
after $N$ is fixed. The coding $X$ respects the order of the nodes,
$X_*(\sigma\nu)$ is the equilibrium probability, and this
probability is exactly the normalization of either $\cH^s|_K$ or
$\cP^s|_K$. Here $K$ is $s$-Ahlfors regular and has no reflection
symmetry.

Let $\sigma_w$ be the average on $[w]$ with respect to $\nu$, and put
\begin{equation}\label{eq:tilt}
 m_w=N^{-|w|}\sigma_w,\qquad e_w=s^{-1}\log\sigma_w,\qquad
 \kappa=\frac{\log r+g_N}{N-1},\qquad C_*=\log\ell+\kappa .
\end{equation}
Keep the definitions of $R_n,A_w,p_{wi}$ in Section~\ref{s:iter},
including the same polynomial rule with \eqref{eq:B} and no pole
terms. Only at the root take instead
\begin{equation}\label{eq:root}
              P_\emptyset(z)=z+z^2/(16N).
\end{equation}
Replace \eqref{eq:discrete} by the following definition of $h_w$
at depth $n$,
\begin{equation}\label{eq:weighted}
 \frac{\displaystyle\sum_{\substack{|v|=n\\v\ne w}}
       m_v\log|p_w-p_v|-C_*}{m_w}
       =-\log R_n-\kappa-\log a_w-e_w+h_w.
\end{equation}
In particular $h_\emptyset=0$.

We verify that the same induction works. Fix $w$ and write
$q_{vj}=\sigma_{vj}/\sigma_w$ for all children at this step,
$q_i=q_{wi}$. Put
\begin{align*}
 T_{wi}={}&\sum_{j\ne i}(q_{wj}-1)
             \log|P_w(z_i)-P_w(z_j)|\\
          &+\sum_{v\ne w}\sum_j(q_{vj}-1)
               \log\left|\frac{p_{wi}-p_{vj}}{p_w-p_v}\right|.
\end{align*}
Then
\begin{align}
 q_i h_{wi}={}&q_i e_{wi}-e_w +N\rc\mathcal E_{wi}(1)+T_{wi}
                   \notag\\
    &+(q_i-1)(\log r+\kappa+\log a_i-\log A_w).
 \label{eq:law-update}
\end{align}
Here at the root $N\rc\mathcal E_{\emptyset,i}(1)$ simply means
the real sibling log correction from \eqref{eq:root}.
To check \eqref{eq:law-update}, multiply the child identity by $q_i$
and the parent identity by $N$, and subtract. In these units the
sum of the masses at parent $v$ is $\sum_j q_{vj}=N m_v/m_w$,
so the old distances for $v\ne w$ cancel exactly. The siblings
carry total weight $N-q_i$ instead of $N-1$, adding
$(1-q_i)\log(R_n A_w)$ to the unweighted increment. In solving
for $q_i h_{wi}$ the $\log R_n$ terms cancel. The remaining
terms give the displayed identity by \eqref{eq:scale}.

At the root the sibling log correction has absolute value at most
$1/4$, since the individual ratios are
$1+(z_i+z_j)/(16N)$. At every other level the bound for
$N\rc\mathcal E$ can likewise be taken at most $1/4$.
The other terms on the right of \eqref{eq:law-update} are
$O_N(\epsilon)$ under the induction assumptions. Indeed, all
$|q_{vj}-1|\le4\epsilon$, the sibling logs are bounded for fixed $N$,
and the second log in $T_{wi}$ has absolute value at most
$C(|B^1_{wv}|+|B^2_{wv}|)$. The row bound applies without change.
This proves $|h_{wi}|\le1$ and closes the induction.

\subsection{The two identifications}

In \eqref{eq:weighted}, $m_w\asymp N^{-n}$, so the discrete
potential tends uniformly to $C_*$. The domination argument of
Proposition~\ref{prop:harmonic} applies using $\sigma\nu$, whose
density is bounded. This proves the equilibrium assertion.

We spell out why the change of law does not spoil the exact
Hausdorff assertion. Let $\chi_j$ be the maximum oscillation of
$\sigma$ on a cylinder of length $j$. Then $\chi_j\to0$.
In \eqref{eq:law-update} we have, uniformly at depth $n$,
\[
              h_{wi}=N\rc\mathcal E_{wi}(1)+o(1).
\]
Indeed, $|q_i-1|+|e_{wi}-e_w|\le C_s\chi_n$, as also for
the other siblings. In the second sum of $T_{wi}$ the shell at
distance $k$ costs at most $C N\chi_{n-k}\eta_k$, summable with
limit zero by dominated convergence. Moreover $|e_l-e_v|\le
C_s\chi_{|v|}$ on every descent from $v$.
Thus the proof of Lemma~\ref{lem:blocks} uses $C_s\chi_j$
in place of $\epsilon_j$, and \eqref{eq:rec} has only an additional
term tending to zero. The special root map does not enter the
comparison of positive-depth polynomials. We conclude $d_h\to0$.

For equal length prefix replacements $F$ the limiting local
distance ratio in Lemma~\ref{lem:micro} is now
\[
        \left(\frac{\sigma(X^{-1}F(x))}{\sigma(X^{-1}x)}\right)^{1/s}.
\]
Lemma~\ref{lem:local} shows that $(\sigma\circ X^{-1})^{-1}\dd\xi$
gives equal mass to all cylinders of a fixed depth, for
$\xi=\cH^s|_K$ or $\cP^s|_K$. Hence this measure normalizes to
$X_*\nu$, proving that $\xi$ normalizes to $X_*(\sigma\nu)$.

Finally subtract the root and divide by $\ell$. Each first-level
piece lies within $O(rN)=o(1/N)$ of $z_i+z_i^2/(16N)$.
The midpoint of the hull is $(1+o(1))/(16N)$. The middle piece
is within $o(1/N)$ of zero since $N$ is odd, and the nearest
other nodes before perturbation have modulus $\sin(\pi/N)$.
The reflection of the middle piece in the midpoint misses the set.
This completes the claim.

\subsection{Choosing the law}

We use an elementary matching fact. Given countable dense subsets
$A,B$ of $(0,1)$, there is an increasing $C^1$ diffeomorphism $H$
of $[0,1]$ onto itself arbitrarily close to the identity in $C^1$
with $H(A)=B$. Enumerate both sets and start with the identity.
At odd steps take the first unpaired member of $A$ and move its
current image to a sufficiently close unused member of $B$. At
even steps take the first unused member of $B$ and move the image
of a sufficiently close unpaired source to it. In both cases use
postcomposition with the identity plus a multiple of a smooth bump
equal to one near the target and supported away from the endpoints
and the finitely many matched values. One may fix the bump before
making the close choice. Make the successive changes in $C^1$
summable with arbitrarily small sum. The limit has positive
derivative and retains every pair.

Apply this to $A$ the $N$-adic rationals in $(0,1)$ and $B=D_0$.
Let $Y(\omega)\in[0,1]$ have base-$N$ digits given by the ranks
of the successive nodes in increasing order, starting at zero.
Then $Y_*\nu$ is Lebesgue measure. Use $\sigma=H'\circ Y$.
An initial collection of $k$ consecutive depth-$n$ cylinders has
mass $H(k/N^n)$. Every gap separates two such groups at a finite
level, and every cut between consecutive cylinders produces a gap.
Thus the desired set of masses is exactly $D_0$.

\section{Polynomial inverse images}\label{s:fibers}

Already for the fair law the cumulative masses in the gaps are
rational. The argument below excludes complete polynomial inverse
images of degree at least three. The change of the root map in
Section~\ref{s:gaps} rules out quadratic inverse images as well.

\begin{proposition}\label{prop:fibers}
Suppose $K\subset\R$ is compact, $s$-Ahlfors regular, $s>0$,
and its equilibrium probability $m$ is normalized $\cH^s|_K$.
If $P$ is a nonconstant polynomial satisfying $P^{-1}(P(K))=K$,
then $\deg P\le2$. In degree two the set is reflection symmetric.
\end{proposition}

\begin{proof}
Make $P$ monic. Subtracting one value in $P(K)$ makes it real,
since all the roots of the resulting polynomial are real.
Write $d=\deg P$ and let $U_m$ denote the log potential of $m$,
constant on $K$ by regularity. Redistribute $m$ by replacing
each $y$ by the uniform probability on the $d$ roots of
$P(z)=P(y)$, with multiplicities. Call the result $\bar m$.
This is well defined by continuity of the multiset of roots.
For $x\in K$, factoring the polynomial twice gives
\[
 U_{\bar m}(x)
   =\frac1d\int\log|P(x)-P(y)|\dd m(y)
   =\frac1d\sum_{P(z)=P(x)} U_m(z)
   =U_m(x).
\]
All the roots belong to $K$. Hence $\bar m=m$ by uniqueness of
equilibrium. In particular over any small real interval of regular
values meeting $P(K)$, the corresponding inverse pieces of $K$
carry equal masses.

Choose a regular value in $P(K)$ and order its roots
$x_1<\cdots<x_d$. Suppose $d\ge3$. Transport from the second piece to the first
by keeping the value of $P$ fixed. The absolute
derivative of this transport at $x_2$ is
\[
       \frac{|P'(x_2)|}{|P'(x_1)|}
          =\prod_{j=3}^d\frac{x_j-x_2}{x_j-x_1}<1.
\]
Thus on a small enough interval it strictly contracts distances.
The two pieces have equal positive finite $\cH^s$ measure,
which is impossible. In degree two the other point of every fiber
is the reflection in the vertex.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{th:AG}]
The set in Section~\ref{s:gaps} has no reflection symmetry.
Apply Proposition~\ref{prop:fibers} and dilate to make the
Hausdorff measure one. An affine change preserves the absence of
polynomial representations and a positive dilation preserves
the ordered masses.

For clarity, let $P_n=f_n\circ\cdots\circ f_1$ be the successive
compositions of polynomials of degrees at least two. If
$P_n^{-1}([-1,1])$ decrease to $K$, membership in $K$ is constant
on every fiber of every fixed $P_j$, since this holds for all
$n\ge j$ in the intersection. The same conclusion holds if $K$
is the nonnormality set of the family $(P_n)$, as in the definition
of generalized Julia set in \cite[\S1.2]{AG}. Indeed, for
$n>j$ write $P_n=Q_n\circ P_j$. Normality of the tail $(Q_n)$ near
$P_j(x)$ gives normality of $(P_n)$ near $x$. Conversely, suppose
$(P_n)$ is normal near $x$. Pass from any subsequence to one
converging spherically uniformly on a closed disk about $x$ inside
this neighborhood. The corresponding $Q_n$ are then uniformly
Cauchy on the image of the disk, which contains a neighborhood
of $P_j(x)$ by openness. This proves normality there, including
at critical values. In either representation, already $P_2$ would
give a complete inverse image of degree at least four.

Even if the decreasing intersection in \cite[Problem~9]{AG} is
read using only real inverse images, $P_1=f_1$ suffices for the
asymmetric example. Admissibility means that $f_1$ has simple
real zeros and all intervening extrema have absolute value at
least one. Hence every point of $[-1,1]$ has all its preimages
real, by monotonicity between the extrema and counting roots with
multiplicity. For $x\in K$, all points over $f_1(x)\in[-1,1]$
thus belong to the real intersection. We again contradict
Theorem~\ref{th:AG}\textup{(ii)}, just proved.
\end{proof}

\phantomsection\addcontentsline{toc}{section}{References}
\begingroup
\small
\par\medskip\noindent{\small\href{https://github.com/AxelHu/lean-formalizations/tree/43ba6db43e486dc40c7808957c4332596774aa90/exact-harmonic}{Lean proofs and reproduction guide}\quad\textperiodcentered\quad\href{https://github.com/AxelHu/lean-formalizations/blob/43ba6db43e486dc40c7808957c4332596774aa90/exact-harmonic/Routes.lean}{Formal statements}}\par

\endgroup
\end{document}